\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.12in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage{xcolor}
\usepackage[hidelinks]{hyperref}
\definecolor{ink}{RGB}{18,70,92}
\definecolor{accent}{RGB}{151,57,19}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Joint laws for torsion in product lattices of shifted integers},pdfauthor={Rui Hao}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}

\newcommand{\E}{\mathbb E}

\newcommand{\GG}{\mathcal G}
\newcommand{\LL}{\mathcal L}
\newcommand{\SA}{\mathfrak S}
\newcommand{\Tor}{\operatorname{Tor}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\allowdisplaybreaks[1]
\author{Rui Hao}
\date{}
\dedicatory{\upshape This is the twenty-fifth paper in the series \emph{Complex Geometry of Integers}.}
\title[Joint laws for torsion in product lattices]{Joint laws for torsion in\\ product lattices of shifted integers}
\subjclass[2020]{Primary 11N60, 11N37. Secondary 11N05, 11N36, 20K01}
\keywords{Elementary divisors, simultaneous products, prime tuples, singular series, limiting distributions}
\begin{document}
\begin{abstract}
We dilate a fixed set of shifts by a common random integer
and take the valuation lattice generated by ratios of the resulting rows
up to height $Y$. We determine the joint leading term of all elementary
divisor multiplicities of its cokernel. After scaling by $12(\log Y)^4/Y$,
the error tends to zero in every finite moment of a weighted sum norm
that measures the full logarithmic torsion order. The coefficients come
from finitely many integral matrices on four positions. For a set of
nineteen shifts we classify all contributing configurations. Exactly
two occur, related by reflection, and each contributes one cyclic
factor of order two. The limiting
vector is a finite mixture of scalar multiples of one random Euler
product. Its scalar factor has no atoms, has support $[1,\infty)$ and
is concentrated on a set of Hausdorff dimension zero. We prove that every
nonzero coefficient comes from an admissible tuple, so a nontrivial
limiting law has no atom at the origin. The proof treats
both unrestricted dilations up to a small multiple of $\sqrt Y$ and a
positive-density family of smooth dilations up to $Y^{13/20}$.
\end{abstract}
\maketitle

\section{The multiplicity vector}

Fix integers $K\ge2$ and $k\ge4$, put $D_k=\operatorname{lcm}(1,\ldots,k)$,
and fix
\[
 B=\{0\le b_1<\cdots<b_k\}\subset D_k\Z .
\]
For integers $Y\ge K$ and $d\ge1$ let $h_i=db_i$. With $p$ always a
prime, define
\[
 V=\bigoplus_{i=1}^k\bigoplus_{p\le Y+h_i}\Z e_{i,p},\qquad
 U_n=\sum_{i,p}v_p(n+h_i)e_{i,p},\qquad
 \GG=\frac{V}{\langle U_n-U_m:K\le n,m\le Y\rangle}.
\]
In multiplicative notation a torsion class is represented by a tuple
some positive power of which is a product of ratios of rows
$(n+h_1,\ldots,n+h_k)$. The same row indices are used in every
coordinate. We study the torsion of this quotient with all rows present.

Write $\mathcal P_*=\{\ell^a:\ell\text{ prime},\ a\ge1\}$.
For a finitely generated abelian group $G$ write $m_e(G)$ for the
multiplicity of $\Z/e\Z$ in the elementary divisor decomposition of
$\Tor G$, with $e\in\mathcal P_*$. Thus a cyclic group of order $12$
has one factor each of orders $3$ and $4$. Set
\[
 M=(m_e(\GG))_e,\qquad Z=Z(Y,d)=\frac{12(\log Y)^4}{Y}M,\qquad
 \|x\|_*=\sum_{e\in\mathcal P_*}(\log e)|x_e|.
\]
Our space is the real sequence space $\mathcal X$ where this norm is
finite. In particular $\|M\|_*=\log|\Tor\GG|$.

\subsection{A finite list of coefficients}
For a finite set $A\subset\Z$ and $t\ge1$ define
\begin{equation}\label{lines}
 \LL_t(A,B)=\Z^{A\times B}\bigg/
 \left\langle\sum_{\substack{a\in A,\ b\in B\\ma-b=j}} e_{a,b}
                 \ :\ 1\le m\le t,\ j\in\Z\right\rangle .
\end{equation}
We allow arbitrary finite integer sets in either argument of this
definition. Translating either set or dilating both by the same
positive integer preserves the presentation up to relabelling nonempty
lines. For $1\le t<k$ put
\[
 \Delta_t=\{(b_j-b_i)/m:i\ne j,\ 1\le m\le t\}.
\]
Let $\mathcal A$ consist of the four-element sets $A\subset\Z$ with
$\min A=0$ that are connected when differences in $\Delta_3$ define
edges. Every such $A$ is contained in $[0,3(b_k-b_1)]$. Define
\[
 w(A)=(m_e(\LL_3(A,B)))_e,\qquad
 V_B(d)=\sum_{A\in\mathcal A} w(A)\SA(dA),
\]
where the singular series of a nonempty finite set is
\[
 \SA(C)=\prod_p\left(1-\frac{\nu_p(C)}p\right)(1-1/p)^{-|C|},\qquad
 \nu_p(C)=|C\bmod p|.
\]
A zero local factor makes the product zero.
The finite list of vectors $w(A)$ is computable by Smith reduction.

\subsection{Two probability spaces}
We use $P^+(d)$ for the largest prime divisor of $d$ and put $P^+(1)=1$.
In each of the following cases choose $d$ uniformly among the indicated
integers, and write $\E_Y$ for expectation.
\begin{enumerate}
\item[(i)] $1\le d\le T$, where $0<\eps<1/6$ is fixed and
$Y^{1/3+\eps}\le T\le c_{K,B}\sqrt Y$ for a sufficiently small fixed
$c_{K,B}>0$.
\item[(ii)] $d\in\mathcal D_Y=\{1\le d\le Y^{13/20}:P^+(d)\le Y^{1/3}\}$.
\end{enumerate}

\begin{theorem}[Joint approximation]\label{approx}
In either probability space, for every fixed real $h\ge1$,
\[
       \lim_{Y\to\infty}\E_Y\|Z(Y,d)-V_B(d)\|_*^h=0 .
\]
\end{theorem}

For the limiting law take independent Bernoulli variables $\xi_p$
with $\Pr(\xi_p=1)=1/p$. For each $A$ replace $\nu_p(dA)$ in $\SA(dA)$
by $\nu_p(A)$ if $\xi_p=0$ and by $1$ otherwise. Denote the resulting
product by $\SA_\infty(A)$. The same variables are used for every $A$.

\begin{theorem}[Joint distribution]\label{distribution}
In both cases $Z(Y,d)$ converges in distribution in $\mathcal X$ to
\[
     V_\infty=\sum_{A\in\mathcal A} w(A)\SA_\infty(A).
\]
All positive moments of the norm and all joint moments of finitely
many coordinates converge. Fix $p_0>8$ larger than every prime divisor
of every nonzero difference in the sets $A\in\mathcal A$. Then
\[
 V_\infty=U W,\qquad
 W=\prod_{p>p_0}\left(\frac{p-1}{p-4}\right)^{\xi_p},
\]
where $U$ is a nonnegative vector taking finitely many values and
depending only on $(\xi_p)_{p\le p_0}$. The independent scalar $W$ is
atomless, has topological support $[1,\infty)$ and gives full measure
to a Borel set of Hausdorff dimension zero. Each coordinate of
$V_\infty$ with at least one positive coefficient $w_e(A)$ is almost
surely positive and has an atomless law.
\end{theorem}

The normalized logarithmic order therefore has limit $\|U\|_*W$.
The same conclusions apply to the normalized excess of the dimension
of $\GG/\ell\GG$ over the free rank of $\GG$, since its unnormalized
value is $\sum_{a\ge1} M_{\ell^a}$. This linear functional has norm
at most $1/\log 2$. For any nonnegative continuous linear functional
$\psi$ with $\psi(w(A))>0$ for some $A$, the support of $\psi(V_\infty)$
is $[\min\psi(U),\infty)$ with a strictly positive left endpoint. In
fact the two-direction argument of Lemma~\ref{automatic} forces every
contributing $A$ to lie in $D_k\Z$. Zero coefficients
in Theorem~\ref{approx} give additive error statements only. For the nineteen shifts in
Section~\ref{examples}, Proposition~\ref{mirror} reduces the entire
leading vector to two reflected configurations and an explicit
product over primes dividing $d$. For the four shifts of
Proposition~\ref{zero} the leading vector vanishes.

\subsection{Relation to earlier work}
The twenty-second paper of this series
\cite[Theorem~1.2]{companion} constructs prescribed torsion summands
in finite product lattices. A construction of many copies of a given
summand leaves open the sizes and multiplicities of all other factors.
Here an integral elimination uniform in $d$ reduces that problem to
counting components. Components with five or more primes may have
arbitrarily many columns as $d$ varies. A bound for the entire
determinantal divisor controls their contribution in $\mathcal X$.

Kowalski \cite[Theorems 1.1 and 1.2]{kow} studied moments and the
distribution of singular series for tuples ranging over growing boxes.
Here the tuples are dilates of finitely many fixed sets. Their dependence
at all large primes reduces to a single divisibility event at each
prime. The resulting logarithmic sum belongs to the classical theory
of additive functions \cite{ew}. We give direct proofs of the distributional
properties needed here. Our analytic input for prime tuples is the
almost-all-differences theorem of Matom\"aki, Radziwi\l\l, Shao, Tao and
Ter\"av\"ainen \cite{mr}. No pointwise prime tuple asymptotic at a
fixed dilation is required.

\section{Integral elimination at a variable dilation}

Write
\[
 \begin{gathered}
 E_-=\sum_{m=1}^k b_m/m,\qquad E_+=\sum_{m=1}^k b_{k+1-m}/m,\\
 R_0=1+E_+-E_-,\qquad L=K+dE_-,\qquad R=1+d(R_0-1).
 \end{gathered}
\]
The following form of the elimination in \cite{companion} makes the
dependence on the prime factors of $d$ explicit. This dependence is
essential in range (ii).

\begin{proposition}\label{elim}
Assume
\begin{equation}\label{threshold}
 Y\ge k\max\{(L+2R)\max(2,R_0+1,P^+(d)),\ K+db_k+k\}.
\end{equation}
Then $[U_n]=0$ for every $K\le n\le Y$ and $[e_{i,p}]=0$ for
$kp\le Y+h_i$. A presentation of $\GG$ has the remaining generators
$e_{i,p}$ and the relations
\[
 \sum_{\substack{(i,p)\ \mathrm{remaining}\\mp-h_i=j}} e_{i,p}=0
       \qquad(1\le m<k,\ K\le j\le Y).
\]
\end{proposition}

\begin{proof}
For $1\le u\le Y+h_i$ let $F_i(u)=\sum_p v_p(u)[e_{i,p}]$ in $\GG$.
The class $c=\sum_i F_i(n+h_i)$ is constant on the given interval.
With $S$ the forward shift, complete additivity at $n=mx$ gives
\[
 \sum_i S^{db_i/m} F_i(x)=c-\sum_i F_i(m)
 \qquad(1\le m\le k,\ K\le x\le Y/m).
\]
Define
\[
 P_0(z)=z^{-E_-}\det(z^{b_i/m})_{m,i=1}^k,\qquad
 P(z)=(z-1)P_0(z^d).
\]
The strict rearrangement inequality gives unique extreme exponents
$E_-,E_+$ in the determinant. Thus $P$ is integral of degree $R$
with constant and leading coefficients in $\{1,-1\}$.

Apply $S-1$ to kill the constants and multiply by the adjugate of
$(S^{db_i/m})$. For clarity, to obtain the recurrence ending at $u$,
take $x=u-dE_+-1$. If $L+R\le u\le(Y+h_i)/k$, then $x\ge K$.
Each exponent $a$ of the cofactor at $(m,i)$ satisfies
$a+h_i/m\le dE_+$ by completing its permutation. Hence
\[
 x+a+1\le u-h_i/m\le (Y+h_i)/m-h_i/m=Y/m.
\]
All the shifted equations are available, giving $P(S)F_i(u-R)=0$.
Consequently $F_i$ on $[L,(Y+h_i)/k]$ extends uniquely to a sequence
$f_i$ on $\Z$ satisfying this recurrence in both directions. Both end
coefficients are units, so this construction preserves torsion.

Set $A_0=\lfloor Y/(k(L+2R))\rfloor$. For $1\le a\le A_0$ the sequence
$f_i(an)-f_i(n)-F_i(a)$ obeys a reversible recurrence of order $2R+1$.
Indeed the companion matrix $C$ advancing a window of $R$ values has
determinant $\pm1$. Apply Cayley--Hamilton to
$\operatorname{diag}(C^a,C,1)$ acting on the two windows and the constant.
This integer matrix identity holds on a power of any abelian group.
For $L\le n\le L+2R$ we have $an\le Y/k$, so the sequence vanishes
on $2R+1$ consecutive integers by additivity. Evaluating its identical
vanishing at $n=0$ gives
\[
 F_i(a)=0,\qquad f_i(an)=f_i(n)\quad(n\in\Z,\ 1\le a\le A_0).
\]
In particular $f_i(dn)=f_i(n)$ by applying the identity to each prime
factor with multiplicity. Multiplication of $P$ by
$1+z+\cdots+z^{d-1}$ gives $(z^d-1)P_0(z^d)$. Restricting this
recurrence to indices $dn$ gives $(S-1)P_0(S)f_i=0$, of order $R_0$.

For $1\le a\le R_0$ with $a\ge L$, we know $f_i(a)=F_i(a)=0$.
For $a<L$ double until $L\le 2^j a<2L\le Y/k$. Then
\[
 f_i(a)=f_i(2^j a)=F_i(2^j a)=jF_i(2)+F_i(a)=0
 \qquad (1\le a\le R_0).
\]
The fixed order recurrence forces $f_i$ to vanish everywhere.
The same doubling argument applied to any $1\le u<L$ now shows
$F_i(u)=0$. This proves the assertion on low primes, and the row $K$
gives $c=0$ by \eqref{threshold}.

One may therefore add the relations killing those generators and
$U_K$, then replace all row differences by the individual rows.
Each remaining $p$ exceeds $k$, satisfies $p-h_i\ge K$, and occurs
in column $i$ only at $j=mp-h_i$ with $m<k$, with coefficient one.
No second remaining prime occurs in that column in the same row.
If $mp-h_i=m'q-h_l$, both $m$ and $m'$ divide $h_i-h_l$. As
$p,q>k$, we obtain $m\mid m'$ and $m'\mid m$. Thus each nonempty
row has exactly one multiplier, proving the stated presentation.
\end{proof}

The right side of \eqref{threshold} is at most $C_{K,B}dP^+(d)$
for a fixed constant $C_{K,B}$. In (i) take
$c_{K,B}\le C_{K,B}^{-1/2}$. In (ii) use $dP^+(d)\le Y^{59/60}$.
The factor $P^+(d)$ also explains a restriction on uniform elimination.
If $d$ is a large prime, $kd\le Y$ and $Y+db_k<d^2$, then
$v_d(n+db_i)=\ind_{d\mid n}$ in every column. Differences of these
valuations relative to column one give a surjection onto $\Z^{k-1}$
already on the low generators.

\begin{lemma}\label{vanish}
The group $\LL_t(A,B)$ is free abelian if $t\le2$ and is zero if
$|A|\le t$.
\end{lemma}
\begin{proof}
For $t\le2$ reverse the signs of the rows in the second direction
when present. Every column has at most one $1$ and at most one $-1$.
Each square minor is zero or a unit by expansion along a column with
at most one entry, since otherwise the selected rows sum to zero.
This proves freeness by Smith normal form.

For $r=|A|\le t$ put $F_a(z)=\sum_b [e_{a,b}]z^b$ with coefficients
in the quotient. For $m=1,\ldots,r$ we have
$\sum_a z^{-ma}F_a(z)=0$. The determinant of this system is a signed
Laurent monomial times a product of factors $1-z^j$ with $j>0$,
by the Vandermonde formula. It acts injectively on finite Laurent
polynomials with coefficients in any abelian group, by the lowest
nonzero term. The adjugate now gives $F_a=0$ for all $a$.
\end{proof}

\begin{lemma}[Automatic admissibility]\label{automatic}
If $A\in\mathcal A$ and $\LL_3(A,B)\ne0$, then $A\subset D_k\Z$.
In particular every such $dA$ is admissible, meaning $\SA(dA)>0$.
\end{lemma}
\begin{proof}
Fix a prime power $p^v\mid D_k$ and take $s=2$ for odd $p$, $s=3$
for $p=2$. For each of $m=1,s$, the powers in $z^{-ma}F_a(z)$
are congruent to $-ma$ modulo $p^v$ because $B\subset D_k\Z$.
Both line equations therefore hold separately on each residue class
of $a$ modulo $p^v$. If two or more classes occur, some class has
at most two elements. Its polynomials vanish by the two equations,
since for distinct $a,a'$ the two-column determinant is a difference
of distinct monomials. At most three positions now remain. All three
original equations hold on these positions, so the preceding
Vandermonde argument kills them as well. Thus the positions are
congruent modulo every such $p^v$, and $0\in A$ gives the assertion.
All primes at most four divide $D_k$, and larger primes cannot be
covered by four residues.
\end{proof}

\section{From the whole group to four primes}

Write $\rho(d)=d/\varphi(d)$. We need an upper bound uniform even on
the exceptional dilations in prime correlation estimates.

\begin{lemma}\label{sieve}
Fix a set $C$ of $q$ distinct integers. In an interval of length
$X\ge3$ the number of integers $n$ for which all $n+dc$, $c\in C$,
are primes exceeding $X^{1/10}$ is
$\ll_C X\rho(d)^q/(\log X)^q$, uniformly in $d\ge1$.
\end{lemma}
\begin{proof}
Let $R'=X^{1/10}$ and let $Q$ be $d$ times the product of all primes
up to a constant larger than $2q$ and all absolute differences in $C$.
For $p\nmid Q$ define
\[
 g_p(n)=\frac{\ind_{p\nmid\prod_{c\in C}(n+dc)}}{1-q/p}-1,\qquad
 \alpha_p=\frac q{p-q}.
\]
Modulo $p$ this function has mean zero, second moment $\alpha_p$ and
absolute value at most one. With both sums over squarefree $b\le R'$
coprime to $Q$ put
\[
 G(n)=\sum_b\prod_{p\mid b}g_p(n),\qquad H=\sum_b\prod_{p\mid b}\alpha_p .
\]
The counted integers satisfy $G(n)=H$. Expanding $G(n)^2$ and averaging
over full periods gives $\sum_n G(n)^2=XH+O((R')^4)$ on the interval.
Indeed the Chinese remainder theorem kills all off-diagonal terms,
and each of $O((R')^2)$ terms incurs error at most a constant times
its period, at most $(R')^2$.

Since $\alpha_p\ge(1-1/p)^{-q}-1$, we have
\[
 H\ge\left(\sum_{\substack{m\le (R')^{1/q}\\(m,Q)=1}}\frac1m\right)^q
 \ge\left(\frac{\varphi(Q)}{Q}\sum_{m\le (R')^{1/q}}\frac1m\right)^q.
\]
For the first inequality group the $q$ integers by the radical of
their product, which is at most $R'$, and allow unrestricted exponents
at the primes of that radical. For the second, remove all factors
supported on primes dividing $Q$ from an unrestricted integer. The
sum of reciprocals of the removed parts is bounded by $Q/\varphi(Q)$.
Divide the second moment by $H^2$ and use $H\ge1$ and
$\varphi(Q)/Q\gg_C 1/\rho(d)$.
\end{proof}

Define the unrestricted counts
\[
 N_A(Y,d)=\#\{Y/4<p\le Y/3:\ p+da\text{ is prime for every }a\in A\}.
\]

\begin{proposition}\label{blocks}
Uniformly for the dilations in (i) and (ii), for large $Y$,
\begin{equation}\label{err}
 \left\| M-\sum_{A\in\mathcal A}w(A)N_A(Y,d)\right\|_*
      \ll_{K,B} d+\frac{Y\rho(d)^5}{(\log Y)^5}.
\end{equation}
\end{proposition}
\begin{proof}
Form a graph whose vertices are the primes appearing in the remaining
generators of Proposition~\ref{elim}. Join two distinct primes when
they occur together in a relation. Grouping all generators of one prime
at one vertex partitions the presentation into a direct sum indexed
by components. It imposes no identifications. Each edge has difference
in $d\Delta_{k-1}$ by the common multiplier property.

A component on $v$ primes has at most $kv$ generators and at most $k$
ones in any row. For rank $r>0$ the torsion order is the greatest
common divisor of the absolute $r$-rowed minors. Hadamard's inequality
on one nonzero minor yields
\[
       \log|\Tor G_{\rm component}|\le \tfrac12 kv\log k.
\]
The bound also holds at rank zero. Thus the weighted norm of the
multiplicities from any union of components is controlled by the number
of their vertices.

Every vertex of a component with at least five primes lies in a
connected five-element subset, obtained by adjoining neighbors one at
a time. Subtracting its least element and dividing by $d$ gives an
integer subset of $[0,4(b_k-b_1)]$. All vertices lie between $Y/k$
and $Y+db_k\le 2Y$ for large $Y$. Applying Lemma~\ref{sieve} with
$X=2Y$ to the finitely many normalized sets bounds the total number
of such five-element subsets by $O_B(Y\rho(d)^5/(\log Y)^5)$. Five
times this bound controls the vertex count.

For the remaining components discard those with a prime within
$(4b_k+1)d$ of any $Y/j$, $1\le j\le k$. Their diameter is at most
$3db_k$, so in total only $O_B(d)$ vertices are discarded. Each
surviving component lies in a single interval
$(Y/(t+1),Y/t]$, $1\le t<k$. Each prime in it has all $k$ columns
and $\lfloor(Y+h_i)/p\rfloor=t$ in every column. Indeed the shifted
endpoints $(Y+h_i)/j$ move by at most $db_k$, and the lower row
bound holds by Proposition~\ref{elim}. Writing its primes as $p+dA$
with $p$ the least prime, its block is exactly $\LL_t(A,B)$, since
$ m(p+da)-db=mp+d(ma-b)$. Lemma~\ref{vanish} leaves only $t=3$
and $|A|=4$ for torsion. In this interval adjacency is exactly the
difference rule for $\mathcal A$.

It remains to compare the surviving components with $N_A$. Bases
within $(8b_k+2)d$ of any endpoint account for $O_B(d)$ tuples.
Away from these endpoints every counted four-set lies in the third
interval with all three multipliers present, and is connected.
If it is not a full component it extends to a connected five-set.
Each five-set contains at most five four-subsets, and a four-subset
uniquely determines its base and normalized set. These extra tuples
therefore cost at most a constant times the preceding five-set bound,
since the finitely many $w(A)$ have bounded norms. This proves
\eqref{err}.
\end{proof}

\section{Averaging over the dilation}

In this section $T=Y^{13/20}$ in case (ii). We first record two
features common to the probability spaces. For every fixed integer
$a\ge1$ and every fixed real $s\ge1$,
\begin{equation}\label{mom}
 \Pr_Y(a\mid d)\longrightarrow 1/a,\qquad
 \limsup_{Y\to\infty}\E_Y\rho(d)^s<\infty.
\end{equation}
Indeed $T<Y^{2/3}$ in (ii), so at most one prime factor can exceed
$Y^{1/3}$. For $Y$ large enough that $a$ has no such factor,
\[
 \#\{d\in\mathcal D_Y:a\mid d\}
 =\lfloor T/a\rfloor-\sum_{Y^{1/3}<p\le T/a}\lfloor T/(ap)\rfloor
 =\frac{T}{a}\big(1-\log(39/20)+o(1)\big).
\]
Here the prime harmonic sum is evaluated by Mertens' theorem, and
the total rounding error is $O(1+\pi(T))=o(T)$. Taking $a=1$
gives positive relative density, and division proves the first
assertion. It is immediate in (i). For uniform $d\le T$ expand over
squarefree divisors to bound the mean of $\rho(d)^s$ by
\[
 \prod_p\left(1+\frac{(1-1/p)^{-s}-1}{p}\right)<\infty .
\]
The probability of divisibility by $b$ is at most $1/b$ in this
unrestricted average. Every nonnegative average in (ii) is at most
a bounded multiple of its unrestricted counterpart, giving
\eqref{mom}.

For $p>p_0$ the local factor of any $\SA(dA)$ in our list is
\begin{equation}\label{factor}
 c_p\left(1+\frac{3}{p-4}\ind_{p\mid d}\right),\qquad
 c_p=(1-4/p)(1-1/p)^{-4}=1+O(p^{-2}).
\end{equation}
Since $(p-1)/(p-4)=(1-1/p)^{-3}(1+O(p^{-2}))$, we have uniformly
\begin{equation}\label{bounds}
 0\le \SA(dA)\ll_B \rho(d)^3,\qquad
 \SA(dA)\gg_B 1\quad\text{if }\SA(dA)>0 .
\end{equation}
The lower bound follows from the positive product of the $c_p$ and
the finite set of possibilities for the small factors.

\begin{proof}[Proof of Theorem~\ref{approx}]
We use \cite[Theorem 1.5 and the paragraph following (1.11)]{mr},
which allows arbitrary fixed distinct integral coefficients. For
fixed $\eta>0$, $X^{1/3+\eta}\le T\le X^{1-\eta}$, and apart from
$o(T)$ values $d\le T$, it gives for the admissible tuples
\[
 \sum_{n\le X}\prod_{a\in A}\Lambda(n+ad)
       =(1+o(1))X\SA(dA),
\]
where $\Lambda$ denotes the von Mangoldt function and admissibility
means $\SA(dA)>0$. Take $X=Y/3$ and $Y/4$ with a common sufficiently
small $\eta>0$. The hypotheses hold in both ranges. A union over
both endpoints and all sets in the finite list still costs $o(T)$
exceptions, hence probability $o(1)$ even in (ii). Subtraction gives
an interval of length $Y/12$. At most $O_B(\sqrt Y\log Y)$ bases
in it have an entry equal to a prime power of exponent at least two.
Their total weight $O_B(\sqrt Y(\log Y)^5)$ is negligible by
\eqref{bounds}. For tuples of primes every logarithm is
$\log Y+O_B(1)$. Thus outside the exceptional set,
\begin{equation}\label{tuples}
 \frac{12(\log Y)^4}{Y}N_A(Y,d)=(1+o(1))\SA(dA)
 \qquad(\SA(dA)>0).
\end{equation}
On inadmissible tuples the count is zero for large $Y$, since some
prime at most four must divide one of the entries, all exceeding $Y/4$.

By \eqref{mom} and \eqref{bounds}, \eqref{tuples} gives convergence
in probability of the difference of the normalized count and its
singular series to zero. The normalized right side of \eqref{err}
is $O_{K,B}(Y^{-7/20}(\log Y)^4+\rho(d)^5/\log Y)$ and tends to
zero in every fixed finite moment. Thus $\|Z-V_B(d)\|_*$ tends to
zero in probability. On all dilations, Lemma~\ref{sieve} for four
entries, \eqref{err} and \eqref{bounds} give
\[
        \|Z\|_*+\|V_B(d)\|_*\ll_{K,B}1+\rho(d)^5 .
\]
By \eqref{mom} this bounds the $2h$-th moments uniformly. Applying
Cauchy--Schwarz on the event that the difference exceeds any fixed
positive tolerance, then letting the tolerance tend to zero, proves
the theorem.
\end{proof}

\section{The common random factor}

\begin{proof}[Proof of Theorem~\ref{distribution}, convergence and moments]
For fixed $w\ge p_0$ truncate each singular series at $p\le w$.
Inclusion-exclusion and \eqref{mom} show joint convergence of
$(\ind_{p\mid d})_{p\le w}$ to $(\xi_p)_{p\le w}$. This proves the
claim in distribution for the truncated sums of weighted series.

To remove the truncation write
\[
 H_w(d)=\prod_{p>w}\left(1+\frac{3}{p-4}\ind_{p\mid d}\right).
\]
For any fixed real $s\ge1$, squarefree expansion of $H_w^s-1$ in
the unrestricted average gives
\[
 \E_Y|H_w(d)-1|^s\le \E_Y(H_w(d)^s-1)
 \ll \prod_{p>w}\left(1+\frac{((p-1)/(p-4))^s-1}{p}\right)-1
 \ll_s 1/w .
\]
In (ii) we again use positive density on the nonnegative difference.
The estimate holds for the independent model as well by monotone
convergence. The random product converges almost surely since
$\sum_{p>p_0}p^{-1}\log((p-1)/(p-4))<\infty$. The deterministic tail
$\prod_{p>w}c_p$ equals $1+O(1/w)$. Truncated series have bounded
moments of every fixed order uniformly in $w$ by the same expansion
and bounded small factors. Applying Cauchy--Schwarz to the $s$-th
power of the product of the truncated series and its tail error
therefore makes the truncation error tend to zero in $L^s$, uniformly
for large $Y$ and also in the limiting model.

All the approximating vectors $V_B(d)$ lie in the fixed finite span
of the $w(A)$. Testing with bounded Lipschitz functions, first at
fixed $w$ and then letting $w$ increase, gives convergence in law in
$\mathcal X$. Theorem~\ref{approx} transfers it to $Z$. The uniform
bounds for higher moments of $\|Z\|_*$ give convergence of all stated
moments by uniform integrability, since each coordinate is continuous
and bounded by $\|Z\|_*/\log 2$. Finally, if $\SA_{\infty,p_0}$ denotes
truncation at $p_0$, then \eqref{factor} gives
\[
       U=\left(\prod_{p>p_0}c_p\right)
          \sum_{A\in\mathcal A}w(A)\SA_{\infty,p_0}(A)
\]
and the asserted independent factorization. By Lemma~\ref{automatic}
every $A$ with $w(A)\ne0$ has strictly positive local factors for
every choice of the small primes. Thus $U_e$ is bounded below by a
positive constant whenever some $w_e(A)>0$. Conditioning on $U$ then
gives the coordinate assertion from the following properties of $W$.
\end{proof}

\begin{proof}[Proof of the properties of $W$]
Put $\lambda_p=\log((p-1)/(p-4))$ and $S=\log W$.
All sums and products below use only $p>p_0$. The numbers
$\lambda_p\sim3/p$ are positive, tend to zero and have divergent sum.

For atomlessness write $\xi_p$ as the product of independent Bernoulli
variables with parameters $2/p$ and $1/2$, independently across primes.
Almost surely infinitely many primes pass the first choice by the
second Borel--Cantelli lemma. Condition on all first choices and all
fair coins except the first $m$ among those passing. Subsets of these
$m$ coins giving any prescribed sum form an antichain by positivity.
Its size is at most $\binom m{\lfloor m/2\rfloor}$, since a uniformly
random maximal chain meets it at most once and contains each subset
of size $j$ with probability $1/\binom mj$. The conditional probability
is thus $O(m^{-1/2})$, which proves the assertion as $m$ increases.

Every nonnegative real number can be approximated by a finite subset
sum of the $\lambda_p$. Simply start where the terms are smaller than
the desired accuracy and stop on reaching the target. Prescribing
that subset up to any larger finite cutoff has positive probability.
The independent remaining sum has expectation tending to zero with
the cutoff, so every neighborhood of the target has positive probability.
This gives support $[0,\infty)$ for $S$.

For the dimension assertion fix an integer $J>2$ and take $x=2^j$.
Consider the three independent events
\[
 \prod_{p\le x}p^{\xi_p}\le x^3,\qquad
 \sum_{x<p\le x^J}\xi_p=0,\qquad
 \sum_{p>x^J}\xi_p\lambda_p\le x^{1-J}.
\]
The first has probability at least $2/3+o(1)$ by Markov's inequality
and $\sum_{p\le x}(\log p)/p=\log x+O(1)$. The second has probability
tending to $1/J$ by Mertens' product formula. The third has probability
tending to one because the expected tail is $O(x^{-J})$. On their
intersection $S$ belongs to a union of at most $x^3$ closed intervals
of length $x^{1-J}$, since the first choices are specified by a
squarefree integer up to $x^3$.

Let $E_J$ be the limsup of these deterministic covers. It has positive
probability under the law of $S$, since every union over $j$ beyond
a cutoff has probability bounded below by a positive constant depending
on $J$. For $s>3/(J-1)$ the sum of the $s$-powers of all lengths is
finite, giving $\dim_{\rm H}E_J\le3/(J-1)$. Enlarge $E_J$ by taking
all translates by the countable additive subgroup generated by the
$\lambda_p$. The dimension bound persists. Membership of the convergent
sum in this Borel set is invariant under finite changes of choices,
so the tail zero-one law gives probability one. Intersect these enlarged
sets over all $J$ to obtain a set of full measure and dimension zero.
Exponentiation is Lipschitz on each bounded interval, giving the result
for $W$ by a countable union.
\end{proof}

\section{Two contrasting coefficient tables}\label{examples}

\begin{proposition}\label{positive}
Let $D=D_{19}$, $B=D(\{0,\ldots,19\}\setminus\{1\})$ and
$A=D\{0,3,5,7\}$. Then $A\in\mathcal A$ and
$\LL_3(A,B)\simeq\Z/2\Z$. In particular the limiting
coordinate indexed by $e=2$ is positive almost surely and has an
atomless distribution.
\end{proposition}
\begin{proof}
The consecutive gaps $3D,2D,2D$ occur among differences in $B$.
Cancel the common dilation $D$ in the matrix. For multiplier $m$
the nonempty row indices $b-ma$ range from $-7m$ to $19$ with only
$1-7m$ missing, by taking the four translates of
$\{0,2,\ldots,19\}$. The three row counts are $26,33,40$,
so the matrix is $99$ by $76$.

For any abelian group $G$ write $F_a(z)=\sum_b f_{a,b}z^b$ for the
images of the generators under a map to $G$, using the undilated
indices. The relations say that the column $(F_a)_a$ lies in the
kernel of $(z^{-ma})_{1\le m\le3,\ a=0,3,5,7}$. Put
$P_j=1+z+\cdots+z^{j-1}$. The signed maximal minors, up to a common
sign, are $z^{-34}(1-z)^2(1-z^2)$ times the following entries.
\begin{equation}\label{cof}
 \begin{aligned}
 C_0&=(1+z)^2(1+z^2), & C_3&=-z^3P_5P_7,\\
 C_5&=z^7(1+z^2)P_3P_7, & C_7&=-z^{13}P_3P_5 .
 \end{aligned}
\end{equation}
Indeed a triple $a<b<c$ gives determinant
$z^{-(a+2b+3c)}(1-z^{b-a})(1-z^{c-a})(1-z^{c-b})$.
The common factor acts injectively on finite Laurent polynomials
over $G$. Cramer's identities, obtained by multiplying a three-column
subsystem by its adjugate, therefore give $C_i F_j=C_j F_i$.
The column of $C_i$ itself satisfies the three equations.

Now $C_3$ is $1$ modulo $1+z$ and $-1$ modulo $1+z^2$.
Thus each of these two moduli is invertible modulo $C_3$ over
$\Z[z]$, as is their product with repetitions $C_0$. Choose
$R_0',R_3'\in\Z[z]$ with $R_0'C_0+R_3'C_3=1$. All solutions have
$F_i=C_i u$ with $u=R_0'F_0+R_3'F_3$. As $C_7$ has degree $19$
with unit leading coefficient, $u$ is constant. The missing power
$z^1$ now imposes precisely $2u=0$ in $F_0$ and gives no other
conditions. Conversely every such $u$ works. Taking the images in
the quotient itself shows that $f_{0,0}=u$ generates it, and taking
$u=1$ in $\Z/2\Z$ proves exact order two. This gives precisely one
nonunit Smith factor, equal to $2$.

The set $A$ occupies one residue at both $2$ and $3$. Larger primes
cannot obstruct four entries. Hence $\SA_\infty(A)>0$ almost surely,
and the claim follows from Theorem~\ref{distribution}.
\end{proof}

\begin{proposition}[The two reflected configurations]\label{mirror}
For $B$ and $D$ as in Proposition~\ref{positive}, exactly two sets
in $\mathcal A$ have $w(A)\ne0$. They are
\[
 A_1=D\{0,3,5,7\},\qquad A_2=7D-A_1=D\{0,2,4,7\}.
\]
Both groups $\LL_3(A_i,B)$ are isomorphic to $\Z/2\Z$.
Writing $\mathbf e_2$ for the unit vector in the coordinate of
order two, we have, for every positive integer $d$,
\begin{equation}\label{mirrorformula}
 V_B(d)=2\SA(A_1)
       \prod_{\substack{p\mid d\\p>19}}\frac{p-1}{p-4}\,\mathbf e_2.
\end{equation}
\end{proposition}
\begin{proof}
Suppose that $\LL_3(A,B)\ne0$. Lemma~\ref{automatic} allows us to
divide both sets by $D$. Write $A/D=\{0,a,b,c\}$ with $0<a<b<c$
and $J=B/D=\{0,2,3,\ldots,19\}$. The group is finitely generated,
so it admits a nonzero homomorphism to the additive group of some
prime field $\mathbb F_\ell$. Denote the generator images by $f_{t,j}$
in the rescaled coordinates. Over $\mathbb F_\ell(z)$ the four
polynomials $F_t=\sum_{j\in J} f_{t,j}z^j$ satisfy
\[
  \sum_{t\in A/D} z^{-mt} F_t=0 \qquad (m=1,2,3).
\]
For columns $u<v<w$ the determinant is, up to sign,
\[
 z^{-(u+2v+3w)}(1-z^{v-u})(1-z^{w-u})(1-z^{w-v}).
\]
Its extreme coefficients are units in every characteristic.
The kernel is therefore spanned by the signed maximal minors, all
nonzero. Comparing the minors on $(0,a,b)$ and $(a,b,c)$ gives
\[
 \operatorname{ord}_0 F_c-\operatorname{ord}_0 F_0=3c-a-b,\qquad
 \deg F_c-\deg F_0=a+b+c .
\]
Both differences are at most $19$, so $4c\le38$. Among
$1\le a<b<c\le9$ exactly $62$ triples satisfy both bounds.
They are all connected, since the positive differences of elements
of $J$ include $1,\ldots,9$.

We give the finite integer calculation explicitly. For each surviving
triple form the matrix in \eqref{lines} with $76$ columns $(t,j)$
and one row for each pair $(m,mt-j)$ that occurs, $1\le m\le3$.
Order rows and columns lexicographically. Scan the rows in order,
taking the first entry $s=\pm1$ in the first row $r$ containing one.
If the pivot column is $i$, replace every other row $v$ by
$v-v_i s r$, then delete $r$ and column $i$. This solves for one
generator over $\Z$ and preserves the presented group.
Repeat until no unit entry remains.

For $59$ triples the residual matrix is zero, so their groups are
free. Each of the other three matrices has just one nonzero column
left. The calculation gives the following values, with $g$ the
gcd of the entries in that column.
\[
\begin{array}{cccc}
\toprule
(a,b,c)&\text{initial rows}&\text{unit pivots}&g\\
\midrule
(2,4,7)&99&75&2\\
(2,6,7)&100&75&1\\
(3,5,7)&99&75&2\\
\bottomrule
\end{array}
\]
The script \texttt{anc/check\_62.py} implements this enumeration.
Each of these three groups is $\Z/g\Z$, proving the classification.

Reflection preserves the number of occupied classes modulo each prime,
so $\SA(dA_1)=\SA(dA_2)$. For $p\le19$ both sets occupy just one
class since $p\mid D$. For $p>19$ the four classes for $A_1$ remain
distinct unless $p\mid d$, in which case they collapse to one.
The resulting multiplier is $(p-1)/(p-4)$, giving \eqref{mirrorformula}.
\end{proof}

For example, if $23\nmid d$, changing $d$ to $23d$ increases the
number of allowed starting classes modulo $23$ from $19$ to $22$.
Thus $V_B(23d)=(22/19)V_B(d)$ and $V_B(23^2d)=V_B(23d)$.
These identities concern the leading vector. The approximation to
the actual multiplicities uses the sampling in Theorem~\ref{approx}.

\begin{proposition}\label{zero}
For $B=r\{0,6,12,24\}$ with any integer $r\ge1$,
$\LL_3(A,B)=0$ for every four-element set $A$. Consequently, for
the dilations of this shape satisfying $B\subset D_4\Z$, the norm of
$Z$ tends to zero in every fixed finite moment.
\end{proposition}
\begin{proof}
We use the extreme degrees of the identity in \cite[(3.2)]{companion}
and derive them here for all $r$. Put $b=\max A$ and set
\[
 F_j(z)=\sum_{a\in A}[e_{a,6rj}]z^{b-a},\qquad
 F(X)=F_0+F_1X+F_2X^2+F_4X^4 .
\]
The three line equations assert that $F$ vanishes at $z^{2r},z^{3r}$
and $z^{6r}$. Indeed substitution at $z^{6r/m}$ groups powers by
$ma-6rj$. Successive division by the three monic linear factors is
valid over the coefficient module, because each difference of two
roots acts injectively. The missing cubic coefficient then gives,
with $u=F_4$,
\[
 F(X)=u(X+z^{2r}+z^{3r}+z^{6r})
            (X-z^{2r})(X-z^{3r})(X-z^{6r}).
\]
If $u\ne0$ has lowest and highest degrees $l,h$, the lowest
degrees of $F_4,F_2,F_1,F_0$ are respectively
$l,l+4r,l+7r,l+13r$, all from unit coefficients in the displayed
product. Moreover $-F_0=(z^{13r}+z^{14r}+z^{17r})u$ has highest
degree $h+17r$. These five distinct degrees cannot all lie in the
four-element set $b-A$. Hence $u=0$, proving the vanishing. Apply
Theorem~\ref{approx} to conclude.
\end{proof}

The second example concerns the first possible order of magnitude.
Larger configurations on the same four columns can carry torsion
\cite{companion}. Their total logarithmic order is negligible at
the normalization of Theorem~\ref{approx}.

\section*{Computational supplement}
The script \texttt{anc/check.py} checks the matrix and generator in
Proposition~\ref{positive}, the $1547$ connected sets for $r=1$ in
Proposition~\ref{zero}, and four local ratios. These two propositions
have independent proofs. The finite calculation in
Proposition~\ref{mirror} uses \texttt{anc/check\_62.py}.
Its output, \texttt{anc/check\_62.txt}, lists all $62$ triples, the row
and pivot counts, the residual gcd (zero for a zero matrix), the free
rank and the torsion order in comma-separated form. Both scripts use
the Python standard library. The first script's output is in
\texttt{anc/check.txt}.

\section*{Author contributions, AI assistance and review}
Rui Hao directed the research on torsion in product lattices of shifted integers and its joint distribution as part of the series Complex Geometry of Integers.

OpenAI's ChatGPT and Codex assisted with the mathematical arguments, the classification of the two reflected configurations, the integer matrix computations and the preparation of the English manuscript. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work, including the main results, without independently checking every proof. He has authorized public posting of this version. The internal checks do not constitute external peer review.

\smallskip
\noindent\textit{Rights notice.} No permission is granted to use this manuscript for training or fine-tuning AI models without the rights holder's express written consent.

\end{document}